\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Popa's classification of amenable subfactors of the hyperfinite II1 factor: a short proof},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}

\newcommand{\TT}{\mathbb T}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\cC}{\mathcal C}
\newcommand{\one}{\mathbf 1}
\newcommand{\ot}{\otimes}
\newcommand{\otN}{\otimes_N}
\newcommand{\IrrC}{\operatorname{Irr}(\cC)}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\id}{id}
\renewcommand{\Re}{\operatorname{Re}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\vac}{\hat1}

\title{Popa's classification of amenable subfactors\\ of the hyperfinite $\mathrm{II}_1$ factor:\\ a short proof}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Popa proved that an extremal subfactor of finite index of the hyperfinite factor \(R\) of type \(\mathrm{II}_1\) is determined by its standard invariant, if the invariant is amenable. We give a short proof. It shows more generally that an amenable rigid \(C^*\)-tensor category with countably many irreducible objects can be realized by bimodules over \(R\) in only one way, up to an automorphism of \(R\), if the dimensions of the bimodules are given. This contains the theorems of Connes, Jones and Ocneanu on outer actions and kernels of amenable groups on \(R\), Popa's theorem on actions of amenable groups on amenable subfactors, the theorem of Popa, Wassermann, Masuda and Tomatsu on minimal actions of compact groups, and the theorem of Connes that an automorphism of the hyperfinite factor of type \(\mathrm{II}_\infty\) that multiplies the trace by a number \(\lambda\ne1\) is determined by \(\lambda\) up to outer conjugacy. The proof transfers Haagerup's proof of the uniqueness of the injective factor of type \(\mathrm{II}_1\) to bimodules. Apart from standard facts it uses only his theorem on almost unitary equivalence in bimodules. At the end we give a short proof of the theorem of Hayashi and Yamagami that every amenable category has such a realization.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(N\subseteq M\) be factors of type \(\mathrm{II}_1\) with a finite index \([M:N]\) in the sense of Jones \cite{Jon83}. The bimodules over \(N\) that are contained in the tensor powers of \(L^2(M)\) form a rigid \(C^*\)-tensor category \(\cC_{N\subseteq M}\), and the multiplication of \(M\) makes \(L^2(M)\) an algebra in this category. This is one form of the \emph{standard invariant} of the subfactor; other forms are the lattice of the higher relative commutants, the paragroup and the planar algebra. The invariant is called \emph{amenable} if \(\|\Gamma\|^2\) is equal to the minimal index of \(N\subseteq M\), where \(\Gamma\) is the principal graph. If \(N\subseteq M\) is extremal, then the minimal index is \([M:N]\). Let \(R\) be the hyperfinite factor of type \(\mathrm{II}_1\).

\begin{maintheorem}[Popa; Tomatsu]\label{thm:A}
Let \(N\subseteq M\) and \(P\subseteq Q\) be subfactors of finite index, where \(M\) and \(Q\) are isomorphic to \(R\). If the standard invariants are amenable, then every isomorphism between them comes from an isomorphism of \(M\) onto \(Q\) that carries \(N\) onto \(P\).
\end{maintheorem}

For finite graphs this was announced by Ocneanu \cite{Ocn88} and proved by Popa \cite{Pop90}; for inclusions of finite direct sums of factors see \cite[Theorem~A and Appendix~B]{BCE25}. In \cite{Pop94} Popa proved that a subfactor of \(R\) is isomorphic to the standard model that is built from the higher relative commutants, if the invariant is amenable and ergodic. This is one of the central results on subfactors. A second proof, by approximate innerness and central freeness, is contained in \cite{Pop94b} and \cite[Theorem~5.1]{Pop95}; it applies also to factors of type \(\mathrm{III}\). With a modification of this proof Popa showed in \cite[Theorem~7.1 and Remark~7.2.1]{Pop99} that ergodicity is not needed for the classification of extremal subfactors; see also \cite[Theorem~4.5]{Pop23}. Another proof of the general case is due to Tomatsu \cite[Theorem~7.2]{Tom21}. He proves a Rokhlin theorem for centrally free actions of amenable categories on properly infinite von Neumann algebras and derives from it that two such actions are conjugate, if they are approximately unitarily equivalent. For subfactors of type \(\mathrm{III}_1\) see also Masuda \cite{Mas05}, who follows Connes's and Haagerup's proofs of the uniqueness of the injective factor of type \(\mathrm{III}_1\). The papers \cite{Pop94} and \cite{Tom21} are long, and the other proofs use several notions and results on subfactors and central sequences. The aim of the present paper is a complete proof of about ten pages.

\subsection{Tensor categories}

Let \(\cC\) be a rigid \(C^*\)-tensor category with simple unit, direct sums and subobjects; see \cite{LoR97}, \cite{NeT13}. Let \(\IrrC\) be a set that contains exactly one object from every isomorphism class of irreducible objects, and let \(m(Z,X)=\dim\Hom(Z,X)\) for \(Z\in\IrrC\). The dimension of \(X\) is \(d(X)\). We call \(\cC\) \emph{amenable} if for every object \(X\) and every \(\eps>0\) there is a finite set \(\Phi\ne\emptyset\) in \(\IrrC\) with
\begin{equation}\label{e:foelner}
\sum_{U\in\Phi}\ \sum_{Z\in\IrrC\setminus\Phi}m(Z,X\ot U)\,d(U)\,d(Z)\le\eps\sum_{U\in\Phi}d(U)^2 .
\end{equation}
There are several equivalent conditions; see \cite{Pop94}, \cite{HiI98}, \cite{HaY00}. In particular \(\cC_{N\subseteq M}\) is amenable if the standard invariant of \(N\subseteq M\) is amenable (Lemma~\ref{l:norm} and Section~\ref{sec:examples}).

Let \(N\) be a factor of type \(\mathrm{II}_1\). A \emph{realization} of \(\cC\) on \(N\) is a unitary tensor functor \(F\) from \(\cC\) into the category of the \(N\)-\(N\)-bimodules that have finite dimension over \(N\) from both sides, such that \(F\) is bijective on the spaces of morphisms (fully faithful). Two realizations \(F\) on \(N\) and \(G\) on \(P\) are \emph{isomorphic} if there are an isomorphism \(\theta:N\to P\) and unitary operators \(U_X:F(X)\to G(X)\) that are natural in \(X\), compatible with the tensor products, and satisfy \(U_X(a\xi b)=\theta(a)U_X(\xi)\theta(b)\) for \(a,b\in N\) and \(\xi\in F(X)\).

\begin{maintheorem}\label{thm:B}
Let \(\cC\) be amenable with countable \(\IrrC\), and let \(F\) and \(G\) be realizations of \(\cC\) on hyperfinite factors \(N\) and \(P\) of type \(\mathrm{II}_1\). Then \(F\) and \(G\) are isomorphic if and only if \(F(X)\) and \(G(X)\) have the same dimension as right modules over \(N\) and \(P\) for all \(X\in\IrrC\).
\end{maintheorem}

\begin{maintheorem}[Hayashi, Yamagami]\label{thm:C}
Let \(\cC\) be amenable with countable \(\IrrC\). There is a realization \(F\) of \(\cC\) on \(R\) such that \(F(X)\) has the dimension \(d(X)\) from both sides for all \(X\).
\end{maintheorem}

Theorem~\ref{thm:C} is contained in \cite[Theorem~7.6]{HaY00}; for the standard invariants of subfactors it is also in \cite[Remark~7.2.1]{Pop99}. So an amenable category acts on \(R\) in exactly one way, if the dimensions are those of \(\cC\). Theorem~\ref{thm:B} is essentially known. Tomatsu \cite[Theorem~5.7, Corollary~5.8]{Tom21} proved for all amenable categories that two centrally free actions on a properly infinite factor are conjugate, if they are approximately unitarily equivalent. On the hyperfinite factor of type \(\mathrm{II}_\infty\) this condition says that the dimensions are the same \cite[Lemma~6.27]{Tom21}. Before that the uniqueness was known on the hyperfinite factor of type \(\mathrm{III}_1\) for finite categories (Izumi \cite[Theorem~2.2]{Izu17}) and for finitely generated strongly amenable ones (Masuda \cite{Mas17}), with proofs that use Popa's theorem. For finite categories and bimodules over a hyperfinite factor of type \(\mathrm{II}_1\), \(\mathrm{II}_\infty\) or \(\mathrm{III}_1\) it is stated by Henriques and Penneys \cite[Theorem~3.10]{HeP23}. Bischoff, Charlesworth, Evington, Giorgetti and Penneys \cite[Theorem~B]{BCE25} have a version for finite categories whose unit need not be simple, with bimodules over finite direct sums of copies of \(R\); there the realizations are classified by the quotients of the left and the right dimensions. Some special cases are older:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The outer actions of a countable amenable group \(G\) on \(R\) are cocycle conjugate, and two injective homomorphisms \(G\to\Out(R)\) with the same obstruction in \(H^3(G,\TT)\) are conjugate (Connes \cite{Con75,Con77} for cyclic groups, Jones \cite{Jon80} for finite groups, Ocneanu \cite{Ocn85}).
\item Two minimal actions of a compact group \(K\) on \(R\) for which only \(e\) acts trivially are conjugate (Popa and Wassermann \cite{PoW92} for Lie groups, Masuda and Tomatsu \cite{MaT07} for all compact groups).
\item Two automorphisms of \(R\ot B(\ell^2)\) that multiply the trace by the same number \(\lambda\ne1\) are outer conjugate (Connes \cite{Con75}). Connes used this in \cite{Con76} to show that there is only one injective factor of type \(\mathrm{III}_\lambda\) for \(0<\lambda<1\).
\item The properly outer actions of a countable amenable group on an amenable subfactor of \(R\) are determined up to cocycle conjugacy by their action on the standard invariant (Popa \cite{Pop10} for strongly amenable subfactors).
\end{enumerate}
From his theorem Popa derived (iii), and (i) for groups of subexponential growth, and with Wassermann (ii) for Lie groups \cite[p.~166]{Pop94}. We explain in Section~\ref{sec:examples} how all these statements follow from Theorem~\ref{thm:B}. For the groups in (i) another short proof is in \cite{Cla26}.

\subsection{The idea of the proof}

Let \(F\) be a realization of \(\cC\) on \(N\cong R\), and let \(v\in F(X)\) be a bounded vector, for example an element of \(M\) if \(F(X)=L^2(M)\). We look for a subfactor \(P\subseteq N\) such that \(v\) almost commutes with \(P\). It should belong to an object \(Y\) of \(\cC\) in the following sense: there are a projection \(p\in N\) and a unitary operator \(u\) from \(pF(Y)\) onto \(L^2(N)\) that commutes with the right action of \(N\) and carries the left action of \(pNp\) into the one of \(P\). Then the vectors in \(F(X)\) that commute with \(P\) form the space \(\Hom(Y,Y\ot X)\). It has finite dimension and depends only on \(\cC\). So \(v\) gets an approximate place in a space that is the same for all realizations, and Theorem~\ref{thm:B} follows from this by going back and forth between \(F\) and \(G\).

To find \(Y\) we take a matrix algebra \(D\subseteq N\) that almost contains certain elements of \(N\). The orthogonal projection of \(L^2(N)\) onto \(D\) almost commutes with these elements. We carry it over to the modules \(F(U)\) for \(U\) in a F\o lner set \(\Phi\) and get subspaces \(K_U\subseteq F(U)\) of finite dimension. Let \(Y=\bigoplus_{U\in\Phi}\bar U\ot K_U\). The operators \(\xi\mapsto v\ot\xi\), cut down to the spaces \(K_U\), define a morphism \(y_v:Y\to Y\ot X\). In the other direction one vector \(\Omega\in F(Y)\) defines a map \(T\) from \(\Hom(Y,Y\ot X)\) to \(F(X)\), and the scalar product of \(T(y_v)\) with \(v\) is close to \(\|v\|^2\).

On the other hand \(N\) contains a subfactor \(P\) that belongs to \(Y\) in the sense above, because right modules over \(N\) are determined by their dimension. This gives an embedding \(\iota\) of \(\Hom(Y,Y\ot X)\) into \(F(X)\), and it turns out that \(T(y)=\sum_jb_j^*\iota(y)b_j\) with \(b_j\in N\). After some corrections \(\sum b_j^*b_j\) and \(\sum b_jb_j^*\) are close to \(1\). By a theorem of Haagerup one unitary element \(w\) of \(N\) can take the place of all the \(b_j\). So \(v\) is close to \(w^*\iota(y_v)w\), and it almost commutes with \(w^*Pw\).

Popa's proof uses subfactors of the same kind. In \cite[proof of Theorem~7.1]{Pop99} they, too, are given by a F\o lner set and by multiplicities that are almost proportional to the dimensions. There such a subfactor is brought close to given elements first locally, under a projection, and then the pieces are put together. Here Haagerup's theorem gives the right position in one step.

If \(\cC\) has only one irreducible object, and if the projection onto \(D\) is replaced by a projection of finite rank as in \cite{Con76}, then this is essentially Haagerup's proof \cite{Haa85} that an injective factor of type \(\mathrm{II}_1\) is hyperfinite. For the category of the representations of a compact group the argument is contained in the reference work \cite[Section~4.6]{HF26}. No Rokhlin theorem, no tunnels and no central sequences are needed. Apart from standard facts on modules over factors of type \(\mathrm{II}_1\) the proof of Theorem~\ref{thm:B} uses only Haagerup's theorem \cite[Theorem~2.3]{Haa89}, of which a short proof is in \cite[Theorem~1.3.1]{HF26}. That the factors are hyperfinite is used only in Lemma~\ref{l:projections}, and that \(\cC\) is amenable only for the lower bound in Lemma~\ref{l:yw} (c).

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. The proof has not yet been reviewed and understood in full by a human reader.

\section{Modules and bimodules}\label{sec:modules}

All factors are supposed to have separable preduals. Let \(N\) be a factor of type \(\mathrm{II}_1\) with the tracial state \(\tau\). Let \(\vac\in L^2(N)\) be the vector that belongs to \(1\), and \(\|a\|_2=\tau(a^*a)^{1/2}\) and \(\|a\|_1=\tau(|a|)\) for \(a\in N\).

\subsection{Right modules}

By a right module we mean a Hilbert space \(H\) with a normal right action of \(N\) whose dimension \(\dim H_N\) in the sense of Murray and von Neumann is finite. Then \(H\) is isomorphic to \(p(\CC^k\ot L^2(N))\) with a projection \(p\in M_k(N)\), and \(\dim H_N=(\Tr\ot\tau)(p)\). Two such modules with the same dimension are isomorphic. Let \(\Hom_N(H,K)\) be the space of the bounded operators from \(H\) to \(K\) that commute with the right action of \(N\), and \(\End_N(H)=\Hom_N(H,H)\). We regard the elements of \(N\) as operators on \(L^2(N)\). So \(\End_N(L^2(N))=N\). The factor \(\End_N(H)\cong pM_k(N)p\) has the trace \(\Tr_H=\Tr\ot\tau\). It does not depend on the choices, and
\begin{equation}\label{e:trace}
\Tr_H(ST)=\Tr_K(TS)\quad\text{for }T\in\Hom_N(H,K),\ S\in\Hom_N(K,H),
\end{equation}
\(\Tr_{L^2(N)}=\tau\) and \(\Tr_H(1)=\dim H_N\).
For \(T\in\Hom_N(H,K)\) let \(\|T\|_2=\Tr_H(T^*T)^{1/2}\). Then \(\|T^*\|_2=\|T\|_2\), \(\|ST\|_2\le\|S\|\,\|T\|_2\) and \(\|ST\|_2\le\|S\|_2\|T\|\).

Let \(H^\circ=\Hom_N(L^2(N),H)\). For \(v\in H^\circ\) we write \(\hat v=v\vac\). The vectors \(\hat v\) are the \emph{bounded} vectors of \(H\); they are dense in \(H\), and \(\hat v\) determines \(v\). We have \(v^*w\in N\) and \(\langle\hat w,\hat v\rangle=\tau(v^*w)\) for \(v,w\in H^\circ\), and \(\|v\|_2=\|\hat v\|\). A finite family \((s_i)\) in \(H^\circ\) with \(\sum_is_is_i^*=1\) is called a \emph{basis} of \(H\). Every \(H\) has a basis. By \eqref{e:trace}
\begin{equation}\label{e:basistrace}
\Tr_H(T)=\sum_i\tau(s_i^*Ts_i)=\sum_i\langle T\hat s_i,\hat s_i\rangle\qquad(T\in\End_N(H)).
\end{equation}

\subsection{Bimodules}

By a bimodule we mean an \(N\)-\(N\)-bimodule \(K\) with normal actions and finite dimensions \(r(K)=\dim K_N\) from the right and \(l(K)=\dim{}_NK\) from the left. The conjugate Hilbert space \(\bar K\) is a bimodule with \(a\bar\xi b=\overline{b^*\xi a^*}\), and \(l(K)=r(\bar K)\). We write \(\Hom(K,K')\) and \(\End(K)\) for the spaces of the bounded operators that commute with both actions. If \(v\in K^\circ\) and \(a,b\in N\), then \(avb\in K^\circ\) with \((avb)\,\hat{}=a\hat vb\).

Let \(H\) be a right module and \(K\) a bimodule. The space \(H\otN K\) is the completion of \(H^\circ\ot K\) with the scalar product \(\langle v\ot\zeta,w\ot\eta\rangle=\langle(w^*v)\zeta,\eta\rangle\). It is a right module, and a bimodule if \(H\) is one. For \(v\in H^\circ\) the operator \(v\ot1_K:K\to H\otN K\) maps \(\zeta\) to \(v\ot\zeta\). For \(T\in\Hom_N(H,H')\) and a map \(S\) of bimodules there are the operators \(T\ot1_K\) and \(1_H\ot S\). If \(v\in H^\circ\) and \(w\in K^\circ\), then \((v\ot1_K)w\in(H\otN K)^\circ\), and from bases \((s_i)\) of \(H\) and \((t_j)\) of \(K\) we get the basis \(((s_i\ot1)t_j)\) of \(H\otN K\). We identify \(L^2(N)\otN K\) with \(K\).

For \(a\in N\) and \(S\in\End(K)\) we have
\begin{equation}\label{e:factortrace}
\Tr_K(aS)=\tau(a)\Tr_K(S),
\end{equation}
because for \(S\ge0\) the functional \(a\mapsto\Tr_K(aS)=\Tr_K(S^{1/2}aS^{1/2})\) is a trace on the factor \(N\). In particular \(\Tr_K(a)=r(K)\tau(a)\). With \eqref{e:basistrace} for a basis of \(H\) this gives
\begin{equation}\label{e:tensortrace}
\Tr_{H\otN K}(T\ot1_K)=r(K)\Tr_H(T)\qquad(T\in\End_N(H)).
\end{equation}
So \(r(K\otN K')=r(K)r(K')\), and in the same way \(l(K\otN K')=l(K)l(K')\).

\begin{lemma}\label{l:leftbounded}
Let \(K\) be a bimodule, \(v\in K^\circ\) and \(a\in N\). Then \(\|a\hat v\|\le r(K)^{1/2}\|v\|\,\|a\|_2\). So there is an element \(\bar v\in\bar K^\circ\) with \((\bar v)\,\hat{}=\overline{\hat v}\).
\end{lemma}

\begin{proof}
We have \(\|a\hat v\|^2=\|av\|_2^2=\Tr_K(avv^*a^*)\le\|v\|^2\Tr_K(aa^*)=\|v\|^2r(K)\|a\|_2^2\). The second statement follows from \(\overline{\hat v}\,a=\overline{a^*\hat v}\).
\end{proof}

\subsection{Rotation}

\begin{lemma}\label{l:coev}
For every bimodule \(K\) there is an \(R_K\in\Hom(L^2(N),\bar K\otN K)\) with \(R_K^*(\overline{\hat v}\ot\hat w)=(v^*w)\,\hat{}\) for \(v,w\in K^\circ\). If \(s_1,\dots,s_k\in K^\circ\) and \((\bar s_i)\) is a basis of \(\bar K\), then \(R_K\vac=\sum_i\overline{\hat s_i}\ot\hat s_i\). We have \(\|R_K\|^2=l(K)\) and \((R_{\bar K}^*\ot1_K)(1_K\ot R_K)=1_K\).
\end{lemma}

\begin{proof}
For \(v\in K^\circ\) and \(\zeta\in K\) we write \(\bar v\ot\zeta\) for \(\overline{\hat v}\ot\zeta\). Let \(\omega=\sum_i\bar s_i\ot\hat s_i\). For \(v\in K^\circ\) we have \(\bar v=\sum_i\bar s_i(\bar s_i^*\bar v)\), and hence
\begin{equation}\label{e:leftbasis}
\hat v=\sum_i(\bar v^*\bar s_i)\,\hat s_i .
\end{equation}
So \(\langle\bar v\ot\hat w,\omega\rangle=\sum_i\langle(\bar s_i^*\bar v)\hat w,\hat s_i\rangle=\langle\hat w,\hat v\rangle=\tau(v^*w)\). For \(a\in N\) it follows that
\[
\langle\bar v\ot\hat w,a\omega\rangle=\langle\overline{va}\ot\hat w,\omega\rangle=\tau(a^*v^*w)=\tau(v^*wa^*)=\langle\bar v\ot\hat wa^*,\omega\rangle=\langle\bar v\ot\hat w,\omega a\rangle .
\]
So \(a\omega=\omega a\). The functional \(a\mapsto\langle a\omega,\omega\rangle\) is a trace on \(N\), since \(\langle ab\,\omega,\omega\rangle=\langle a\omega b,\omega\rangle=\langle a\omega,b^*\omega\rangle=\langle ba\,\omega,\omega\rangle\). Hence \(\hat a\mapsto a\omega\) defines a map \(R_K\) of bimodules with \(\|R_K\|=\|\omega\|\), and the formula for \(R_K^*\) follows from what we have shown. We have \(\|\omega\|^2=\sum_i\langle\bar s_i\ot\hat s_i,\omega\rangle=\sum_i\tau(s_i^*s_i)=\sum_i\|\hat s_i\|^2\), and this is \(\sum_i\|\bar s_i\|_2^2=\dim\bar K_N=l(K)\). Finally \((R_{\bar K}^*\ot1)(\hat v\ot\omega)=\sum_i(\bar v^*\bar s_i)\hat s_i=\hat v\) by \eqref{e:leftbasis}.
\end{proof}

\begin{lemma}\label{l:rotation}
Let \(K\), \(L\), \(M\) be bimodules and \(t\in\Hom(M,L\otN K)\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is exactly one \(t^\sharp\in\Hom(\bar K,\bar M\otN L)\) such that
\begin{equation}\label{e:rotation}
\langle t^\sharp\bar\xi,\ \bar\zeta\ot\hat v\rangle=\langle t\zeta,\ (v\ot1_K)\xi\rangle
\end{equation}
for all \(v\in L^\circ\) and all bounded vectors \(\zeta\in M\), \(\xi\in K\). We have \(t^{\sharp\sharp\sharp}=t\).
\item If \(K\) and \(M\) are irreducible, \(s,t\in\Hom(M,L\otN K)\) and \(s^*t=c1\), then \((s^\sharp)^*t^\sharp=c\,\dfrac{l(M)}{l(K)}\,1\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The vectors \(\bar\zeta\ot\hat v\) span a dense subspace. So there is at most one \(t^\sharp\). Let \(t^\sharp=(1\ot1\ot R_{\bar K}^*)(1\ot t\ot1)(R_M\ot1)\), a map \(\bar K\to\bar M\otN M\otN\bar K\to\bar M\otN L\otN K\otN\bar K\to\bar M\otN L\), and let \((s_i)\) be a basis of \(K\). By Lemma~\ref{l:coev} \(R_{\bar K}\vac=\sum_i\hat s_i\ot\overline{\hat s_i}\), and for \(\zeta=\hat z\) with \(z\in M^\circ\)
\[
(t^\sharp)^*(\bar\zeta\ot\hat v)=\sum_ic_i\,\overline{\hat s_i}\,,\qquad c_i=z^*t^*(v\ot1)s_i\in N .
\]
Since \(c_i\overline{\hat s_i}=\overline{s_ic_i^*\vac}\) and \(\sum_is_is_i^*=1\), this is
\begin{equation}\label{e:rotationadjoint}
(t^\sharp)^*(\bar\zeta\ot\hat v)=\overline{(v\ot1)^*t\zeta}\,,
\end{equation}
and \eqref{e:rotation} follows. Let \(\beta_t(\zeta,v,\xi)=\langle t\zeta,(v\ot1)\xi\rangle\) for bounded vectors \(\zeta\), \(\xi\) and \(v\in L^\circ\). By \eqref{e:rotation} \(\beta_{t^\sharp}(\bar\xi,\bar\zeta,v)=\beta_t(\zeta,v,\xi)\). We apply this three times and get \(\beta_{t^{\sharp\sharp\sharp}}=\beta_t\).

(b) \((s^\sharp)^*t^\sharp\) is a number \(c'\). Let \((v_j)\) be a basis of \(L\), and let \(z_i\in M^\circ\) be such that \((\bar z_i)\) is a basis of \(\bar M\). Then the elements \((\bar z_i\ot1)v_j\) form a basis of \(\bar M\otN L\). By \eqref{e:trace}, \eqref{e:basistrace} and \eqref{e:rotationadjoint}
\[
\begin{aligned}
c'\,l(K)&=\Tr_{\bar M\otN L}\bigl(t^\sharp(s^\sharp)^*\bigr)=\sum_{i,j}\langle(v_j\ot1)^*t\hat z_i,\,(v_j\ot1)^*s\hat z_i\rangle\\
&=\sum_i\langle t\hat z_i,s\hat z_i\rangle=c\sum_i\|\hat z_i\|^2=c\,l(M).
\end{aligned}\qedhere
\]
\end{proof}

\begin{corollary}\label{c:ratio}
Let \(K\), \(L\), \(M\) be irreducible with \(\Hom(M,L\otN K)\ne0\). Then
\[
l(K)\,r(M)=\Bigl(\frac{r(L)}{l(L)}\Bigr)^{1/2}\bigl(l(K)r(K)\,l(M)r(M)\bigr)^{1/2} .
\]
\end{corollary}

\begin{proof}
Let \(t\ne0\). By part (b) of the lemma for \(t\), for \(t^\sharp:\bar K\to\bar M\otN L\) and for \(t^{\sharp\sharp}:\bar L\to K\otN\bar M\) the relation \(t^{\sharp\sharp\sharp}=t\) gives \(\frac{l(M)}{l(K)}\cdot\frac{r(K)}{l(L)}\cdot\frac{r(L)}{r(M)}=1\). So \(\frac{r(M)}{l(M)}=\frac{r(L)}{l(L)}\cdot\frac{r(K)}{l(K)}\), and this is the statement.
\end{proof}

So the quotient \(l/r\) is multiplicative on the irreducible bimodules. This is known; its square root is called the \emph{modular distortion} in \cite[Definition~3.1 and Remark~3.5]{BCE25}.

\subsection{Realizations}

Let \(F\) be a realization of \(\cC\) on \(N\). We can suppose that \(\cC\) is strict, and we identify \(F(X\ot X')\) with \(F(X)\otN F(X')\). All maps of bimodules between the \(F(X)\) come from morphisms of \(\cC\), and we denote them by the same letters. We write \(r(X)\) and \(l(X)\) for \(r(F(X))\) and \(l(F(X))\). The bimodules \(F(\bar X)\) and \(\overline{F(X)}\) are isomorphic. For \(U\in\IrrC\) we choose a unitary isomorphism and identify them. Then \eqref{e:rotation} defines for \(Z,U\in\IrrC\) a linear bijection \(t\mapsto t^\sharp\) of \(\Hom(Z,X\ot U)\) onto \(\Hom(\bar U,\bar Z\ot X)\). By Lemma~\ref{l:coev} the maps \(R_{F(U)}\) and \(R_{\overline{F(U)}}\) solve the conjugate equations. So by the definition of the dimension in \cite{LoR97}
\begin{equation}\label{e:dimension}
l(U)\,r(U)=d(U)^2\qquad(U\in\IrrC).
\end{equation}
With Corollary~\ref{c:ratio} we get for every object \(X\) a number \(\lambda_X\) such that
\begin{equation}\label{e:lambda}
l(U)\,r(Z)\le\lambda_X\,d(U)\,d(Z)\qquad\text{if }U,Z\in\IrrC\text{ and }m(Z,X\ot U)\ne0 .
\end{equation}

For an object \(Y\ne0\) let \(\tr_Y(y)=r(Y)^{-1}\Tr_{F(Y)}(y)\) for \(y\in\End(Y)\). This is a faithful tracial state. If \(Y=\bigoplus_UU\ot K_U\) with \(U\in\IrrC\) and finite-dimensional Hilbert spaces \(K_U\), then \(y=\bigoplus_U1_U\ot y_U\) and
\begin{equation}\label{e:trY}
\tr_Y(y)=r(Y)^{-1}\sum_Ur(U)\Tr(y_U).
\end{equation}
So \(\tr_Y\) depends only on the numbers \(r(U)\). For \(y\in\Hom(Y,Y')\) let \(\|y\|_2=\tr_Y(y^*y)^{1/2}\).

\section{F\o lner sets and projections of finite rank}\label{sec:foelner}

\begin{lemma}\label{l:norm}
Let \(X\) be an object with \(X\cong\bar X\), such that every \(Z\in\IrrC\) is contained in some \(X^{\ot k}\), and let \(\Gamma_X\) be the operator on \(\ell^2(\IrrC)\) with the matrix \((m(Z,X\ot U))_{Z,U}\). If \(\|\Gamma_X\|=d(X)\), then \(\cC\) is amenable.
\end{lemma}

\begin{proof}
Let \(c(U,Z)=d(X)^{-1}m(Z,X\ot U)d(U)d(Z)\). Since \(X\cong\bar X\), this is symmetric, and \(\sum_Zc(U,Z)=d(U)^2\). Let \(0<\eta<1\). There is a function \(f\ge0\) on \(\IrrC\) with finite support, \(\sum_Ud(U)^2f(U)^2=1\) and \(\sum_{U,Z}c(U,Z)f(U)f(Z)\ge1-\eta\). Hence \(\sum_{U,Z}c(U,Z)(f(U)-f(Z))^2\le2\eta\), and by the Cauchy--Schwarz inequality
\[
\sum_{U,Z}c(U,Z)\,|f(U)^2-f(Z)^2|\le(2\eta)^{1/2}\cdot2 .
\]
For \(s>0\) let \(\Phi_s\) be the set of all \(U\) with \(f(U)^2>s\). The left side is the integral over \(s\) of twice the sum of the \(c(U,Z)\) with \(U\in\Phi_s\), \(Z\notin\Phi_s\), and \(\sum_{U\in\Phi_s}d(U)^2\) has the integral \(1\). So there is an \(s\) such that \eqref{e:foelner} holds for \(\Phi=\Phi_s\) with \(\eps=d(X)(2\eta)^{1/2}\).

Let \(\Phi\) satisfy \eqref{e:foelner} for \(X\) and \(\eps\), and let \(k\ge1\). The number \(m(Z,X^{\ot k}\ot U)\) counts the paths of length \(k\) from \(U\) to \(Z\) in the graph with the matrix \(\Gamma_X\). A path from \(\Phi\) to the complement leaves \(\Phi\) for the first time in one of its \(k\) steps, say in the step from \(U_1\) to \(U_2\) after \(j\) steps. Since \(X\cong\bar X\), we have \(\sum_Um(U_1,X^{\ot j}\ot U)d(U)=d(X)^jd(U_1)\) and \(\sum_Zm(Z,X^{\ot(k-1-j)}\ot U_2)d(Z)=d(X)^{k-1-j}d(U_2)\). So \eqref{e:foelner} holds for \(X^{\ot k}\) and \(\Phi\) with \(k\,d(X)^{k-1}\eps\) in the place of \(\eps\), and then also for the subobjects of \(X^{\ot k}\). Every object is a finite direct sum of such subobjects for several \(k\), and for the sum we add the bounds.
\end{proof}

Now let \(N\) be hyperfinite. So for every finite subset of \(N\) and every \(\kappa>0\) there is a matrix algebra \(D\subseteq N\) of arbitrarily large size, \(1\in D\), such that the elements of the subset have a distance less than \(\kappa\) from \(D\) for \(\|\cdot\|_2\). We write \(\Tr\) and \(\|\cdot\|_{\HS}\) for the usual trace and the Hilbert--Schmidt norm of operators between Hilbert spaces.

\begin{lemma}\label{l:projections}
Let \(H_1,\dots,H_k\) be right modules over \(N\), let \(\mathcal T\) be a finite set of operators that belong to the spaces \(\Hom_N(H_i,H_j)\), and let \(\kappa>0\) and \(c_0>0\). There are a number \(c\ge c_0\) and projections \(q_i\) of finite rank on \(H_i\), whose ranges consist of bounded vectors, such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(|\Tr(q_iT)-c\Tr_{H_i}(T)|\le\kappa c\,\|T\|\) for all \(T\in\End_N(H_i)\),
\item \(\|q_jT-Tq_i\|_{\HS}^2\le\kappa c\) for all \(T\in\mathcal T\) with \(T\in\Hom_N(H_i,H_j)\).
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(D\subseteq N\) be a subalgebra with \(1\in D\) that is isomorphic to \(M_n(\CC)\), and let \(e\) be the projection of \(L^2(N)\) onto \(D\vac\). For matrix units \(e_{ij}\) of \(D\) the vectors \(n^{1/2}e_{ij}\vac\) form an orthonormal basis of this space. So for \(a\in N\)
\begin{equation}\label{e:etrace}
\Tr(ea)=n\sum_{i,j}\tau(e_{ij}^*ae_{ij})=n^2\tau(a).
\end{equation}
If \(a=a_0+a_1\) with \(a_0\in D\), then \(a_0\) commutes with \(e\), and \eqref{e:etrace} gives \(\|ea-ae\|_{\HS}\le2n\|a_1\|_2\). So for finitely many \(a\in N\) we can make all the numbers \(n^{-1}\|ea-ae\|_{\HS}\) as small as we want, and \(n\) as large as we want.

Let \(W_i:H_i\to\CC^m\ot L^2(N)\) be isometries that commute with the right action of \(N\), \(p_i=W_iW_i^*\in M_m(N)\) and \(e_m=1\ot e\). For \(T\in\Hom_N(H_i,H_j)\) let \(\tilde T=W_jTW_i^*\in M_m(N)\). We take \(D\) such that \(\|e_ma-ae_m\|_{\HS}\le\kappa_0n\) for \(a=p_i\) and \(a=\tilde T\), \(T\in\mathcal T\), where \(\kappa_0>0\) is small. Let \(f_i=W_i^*e_mW_i\). This is an operator of finite rank with \(0\le f_i\le1\), and by \eqref{e:etrace} \(\Tr(f_iT)=\Tr(e_m\tilde T)=n^2\Tr_{H_i}(T)\) for \(T\in\End_N(H_i)\). Furthermore
\[
f_i-f_i^2=W_i^*e_m(1-p_i)e_mW_i,\qquad (1-p_i)e_mW_i=(1-p_i)(e_mp_i-p_ie_m)W_i ,
\]
and so \(\Tr(f_i-f_i^2)\le\kappa_0^2n^2\). Let \(q_i\) be the spectral projection of \(f_i\) for \([\frac12,1]\). Since \(|s-1_{[1/2,1]}(s)|\le2(s-s^2)\) for \(0\le s\le1\), the trace norm of \(f_i-q_i\) is at most \(2\kappa_0^2n^2\), and so is \(\|f_i-q_i\|_{\HS}^2\). This gives (a) with \(c=n^2\). For \(T\in\mathcal T\) we have \(f_jT-Tf_i=W_j^*(e_m\tilde T-\tilde Te_m)W_i\), and (b) follows. The range of \(q_i\) is contained in the range of \(f_i\), and this is contained in \(W_i^*(\CC^m\ot D\vac)\). So it consists of bounded vectors.
\end{proof}

\section{From a vector to a morphism and back}\label{sec:object}

In this section and in the next one \(\cC\) is amenable, \(N\) is hyperfinite, \(F\) is a realization of \(\cC\) on \(N\), \(X\) is an object of \(\cC\), and \(v\in F(X)^\circ\) with \(\|v\|_2=1\). We write \(o(1)\) for numbers that become as small as we want, if the set \(\Phi\) and then the projections \(q_U\) below are chosen suitably. The bounds may depend on \(X\) and \(v\).

\subsection{The object}

Let \(\Phi\subseteq\IrrC\) satisfy \eqref{e:foelner} for \(X\) with a small number \(\eps\). For \(U,Z\in\Phi\) let \(B(Z,U)\) be an orthonormal basis of \(\Hom(Z,X\ot U)\) for the scalar product \(\langle t,s\rangle1=s^*t\). We apply Lemma~\ref{l:projections} to the modules \(F(U)\), \(U\in\Phi\), and to the operators
\[
t^*(v\ot1_U):F(U)\to F(X)\otN F(U)\to F(Z)\qquad(U,Z\in\Phi,\ t\in B(Z,U))
\]
with a number \(\kappa\) that is small in comparison with \(\eps\), \(|\Phi|\) and the numbers \(d(U)\), \(l(U)\), \(r(U)\), \(U\in\Phi\). We get a number \(c\) and projections \(q_U\) on \(F(U)\). Let \(K_U\) be the range of \(q_U\), and
\[
Y=\bigoplus_{U\in\Phi}\bar U\ot K_U .
\]
By (a) of the lemma \(\dim K_U=(1+o(1))\,c\,r(U)\) and
\begin{equation}\label{e:rY}
r(Y)=\sum_{U\in\Phi}l(U)\dim K_U=(1+o(1))\,c\sum_{U\in\Phi}d(U)^2 .
\end{equation}
We take \(c\) so large that \(r(Y)\ge1\).

For \(w\in F(X)^\circ\), \(U,Z\in\Phi\) and \(t\in\Hom(Z,X\ot U)\) let
\begin{equation}\label{e:theta}
\theta_t(w)=q_Z\,t^*(w\ot1_U)|_{K_U}\in B(K_U,K_Z)\qquad\text{and}\qquad \tilde t=\Bigl(\frac{l(U)}{l(Z)}\Bigr)^{1/2}t^\sharp .
\end{equation}
By Lemma~\ref{l:rotation} (b) the \(\tilde t\) with \(t\in B(Z,U)\) form an orthonormal basis of \(\Hom(\bar U,\bar Z\ot X)\). Let
\[
y_w=\sum_{U,Z\in\Phi}\ \sum_{t\in B(Z,U)}\tilde t\ot\theta_t(w)\ \in\ \Hom(Y,Y\ot X).
\]
The map \(w\mapsto y_w\) is linear. In the same way we define \(y_a\in\End(Y)\) for \(a\in N\), with the unit object in the place of \(X\). By \eqref{e:rotation} \((1_U)^\sharp=1_{\bar U}\), because \(\bar\zeta\ot\hat a=\bar\zeta a=\overline{a^*\zeta}\), and so \(y_a=\bigoplus_U1_{\bar U}\ot q_Ua|_{K_U}\). In particular \(y_1=1\), and \(y_a\ge0\) for \(a\ge0\).

\begin{lemma}\label{l:yw}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(y_w^*y_w\le y_{w^*w}\) and \(\|y_w\|\le\|w\|\) for \(w\in F(X)^\circ\).
\item \(|\tr_Y(y_a)-\tau(a)|\le o(1)\|a\|\) for \(a\in N\).
\item \(\|y_v\|_2=1+o(1)\).
\item \(\|y_{aw}\|_2^2\le\|w\|^2r(X)\tr_Y(y_{aa^*})\) for \(a\in N\) and \(w\in F(X)^\circ\).
\end{enumerate}
\end{lemma}

\begin{proof}
For \(U\in\Phi\) let \(q_{X,U}=\sum_{Z\in\Phi}\sum_{t\in B(Z,U)}t\,q_Z\,t^*\), a projection on \(F(X\ot U)\). Since the \(\tilde t\) are orthonormal, we get
\begin{gather}
y_w^*y_w=\bigoplus_{U\in\Phi}1_{\bar U}\ot q_U(w\ot1_U)^*q_{X,U}(w\ot1_U)|_{K_U},\notag\\
\|y_w\|_2^2=r(Y)^{-1}\sum_{U\in\Phi}l(U)\,\|q_{X,U}(w\ot1_U)q_U\|_{\HS}^2 .\label{e:ystary}
\end{gather}
This gives (a), because \((w\ot1)^*(w\ot1)=w^*w\) on \(F(U)\). By Lemma~\ref{l:projections} (a) and \eqref{e:factortrace} \(\Tr(q_Ua)=c\,r(U)\tau(a)+o(1)c\|a\|\). With \eqref{e:trY} and \eqref{e:rY} we get (b).

(d) The maps \(t\) commute with the left action of \(N\). So
\[
\|q_{X,U}(aw\ot1)q_U\|_{\HS}^2\le\|w\|^2\Tr(q_{X,U}aa^*)=\|w\|^2\sum_{Z\in\Phi}m(Z,X\ot U)\Tr(q_Zaa^*) .
\]
We multiply with \(l(U)\) and take the sum over \(U\). Since \(\sum_{U\in\IrrC}l(U)\,m(U,\bar X\ot Z)=l(\bar X\ot Z)=r(X)l(Z)\), the result is at most \(\|w\|^2r(X)\sum_{Z\in\Phi}l(Z)\Tr(q_Zaa^*)\), and this is \(\|w\|^2r(X)\,r(Y)\tr_Y(y_{aa^*})\).

(c) By (a) and (b) \(\|y_v\|_2^2\le\tr_Y(y_{v^*v})\le1+o(1)\). Let \(T_t=t^*(v\ot1_U)\) for \(t\in B(Z,U)\). By Lemma~\ref{l:projections}
\[
\|q_ZT_tq_U\|_{\HS}^2\ge\|T_tq_U\|_{\HS}^2-o(1)c=\Tr(q_UT_t^*T_t)-o(1)c\ge c\Tr_{F(U)}(T_t^*T_t)-o(1)c .
\]
Let \(e_U\) be the projection of \(F(X\ot U)\) onto the sum of all irreducible subobjects that do not belong to \(\Phi\). Then \(\sum_{Z\in\Phi}\sum_{t\in B(Z,U)}tt^*=1-e_U\), and by \eqref{e:factortrace} and \eqref{e:trace}
\[
\begin{aligned}
\sum_{Z\in\Phi}\sum_{t\in B(Z,U)}\Tr_{F(U)}(T_t^*T_t)
&=\Tr_{F(U)}(v^*v)-\Tr_{F(X\ot U)}\bigl(e_U(vv^*\ot1_U)\bigr)\\
&\ge r(U)-\|v\|^2\sum_{Z\notin\Phi}m(Z,X\ot U)\,r(Z).
\end{aligned}
\]
We multiply with \(l(U)\) and take the sum over \(U\in\Phi\). By \eqref{e:dimension}, \eqref{e:lambda} and \eqref{e:foelner} the result is at least \((1-\|v\|^2\lambda_X\eps)\sum_{U\in\Phi}d(U)^2\). With \eqref{e:ystary} and \eqref{e:rY} we get \(\|y_v\|_2^2\ge1-o(1)\).
\end{proof}

\subsection{The way back}

For \(U\in\Phi\) let \(E_U\) be an orthonormal basis of \(K_U\). It consists of bounded vectors, and by Lemma~\ref{l:leftbounded} the conjugate vectors are bounded, too. So there is an \(\Omega\in F(Y)^\circ\) with
\begin{equation}\label{e:omega}
\hat\Omega=\sum_{U\in\Phi}\Bigl(\frac{l(U)}{r(Y)}\Bigr)^{1/2}\sum_{\xi\in E_U}\bar\xi\ot\xi\ \in\ \bigoplus_{U\in\Phi}F(\bar U)\ot K_U=F(Y).
\end{equation}
Let \(T(y)=(\Omega^*\ot1_X)\,y\,\Omega\in F(X)^\circ\) for \(y\in\Hom(Y,Y\ot X)\), and \(T(y)=\Omega^*y\,\Omega\in N\) for \(y\in\End(Y)\).

\begin{lemma}\label{l:duality}
\(\langle T(y)\vac,\hat w\rangle=\tr_Y(y_w^*y)\) for \(y\in\Hom(Y,Y\ot X)\) and \(w\in F(X)^\circ\), and also for \(y\in\End(Y)\) and \(w\in N\).
\end{lemma}

\begin{proof}
The space \(\Hom(Y,Y\ot X)\) is spanned by the elements \(y=\tilde t\ot\theta\) with \(U,Z\in\Phi\), \(t\in B(Z,U)\) and \(\theta\in B(K_U,K_Z)\). For such an element \(y_w^*y=1_{\bar U}\ot\theta_t(w)^*\theta\) by the orthonormality of the \(\tilde t\), and so \(\tr_Y(y_w^*y)=r(Y)^{-1}l(U)\Tr(\theta_t(w)^*\theta)\). On the other hand \((\Omega\ot1_X)\hat w=\hat\Omega\ot\hat w\), and by \eqref{e:omega}, \eqref{e:theta} and \eqref{e:rotation}
\[
\begin{aligned}
\langle T(y)\vac,\hat w\rangle&=\langle y\hat\Omega,\hat\Omega\ot\hat w\rangle
=\frac{(l(U)l(Z))^{1/2}}{r(Y)}\sum_{\xi\in E_U}\sum_{\zeta\in E_Z}\langle\tilde t\bar\xi,\bar\zeta\ot\hat w\rangle\,\langle\theta\xi,\zeta\rangle\\
&=\frac{l(U)}{r(Y)}\sum_{\xi,\zeta}\langle t\zeta,(w\ot1_U)\xi\rangle\,\langle\theta\xi,\zeta\rangle
=\frac{l(U)}{r(Y)}\sum_{\xi}\langle t\theta\xi,(w\ot1_U)\xi\rangle .
\end{aligned}
\]
The last sum is \(\sum_\xi\langle\theta\xi,\theta_t(w)\xi\rangle=\Tr(\theta_t(w)^*\theta)\).
\end{proof}

In particular \(t_0=T(1)=\Omega^*\Omega\) satisfies \(\tau(a^*t_0)=\tr_Y(y_a^*)\), and by Lemma~\ref{l:yw} (b)
\begin{equation}\label{e:tzero}
\|t_0-1\|_1=o(1).
\end{equation}

\section{Copies of an object}\label{sec:copies}

\begin{definition}\label{d:copy}
Let \(Y\) be an object with \(r(Y)\ge1\). A \emph{copy} of \(Y\) in \(N\) is a pair \((p,u)\) of a projection \(p\in N\) with \(\tau(p)=r(Y)^{-1}\) and a unitary operator \(u:pF(Y)\to L^2(N)\) that commutes with the right action of \(N\).
\end{definition}

For every projection \(p\) of this trace there is such a \(u\). For by \eqref{e:factortrace} the right module \(pF(Y)\) has the dimension \(\Tr_{F(Y)}(p)=\tau(p)r(Y)=1\). Let \((p,u)\) be a copy of \(Y\). The morphisms \(y\in\Hom(Y,Y\ot X)\) commute with \(p\). So we can define
\[
\iota_u(y)=(u\ot1_X)\,y\,u^*\in F(X)^\circ\qquad(y\in\Hom(Y,Y\ot X)).
\]
Let \(N_u=u(pNp)u^*\), where \(pNp\) acts on \(pF(Y)\) from the left. These operators commute with the right action of \(N\), and so \(N_u\) is a subfactor of \(\End_N(L^2(N))=N\).

\begin{lemma}\label{l:copy}
Let \((p,u)\) be a copy of \(Y\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have \(\iota_u(y)^*\iota_u(y')=\iota_u(y^*y')\) for \(y,y'\in\Hom(Y,Y\ot X)\), \(\|\iota_u(y)\|\le\|y\|\) and \(\|\iota_u(y)\|_2=\|y\|_2\). For \(y\in\End(Y)\) we have \(\tau(\iota_u(y))=\tr_Y(y)\). Moreover \(s\,\iota_u(y)=\iota_u((1_Y\ot s)y)\) for \(s\in\Hom(X,X')\), and \((\iota_u(y)\ot1_{X'})\,\iota_u(y')=\iota_u((y\ot1_{X'})y')\) for \(y\in\Hom(Y,Y\ot X)\), \(y'\in\Hom(Y,Y\ot X')\).
\item If \(w\in N\) is unitary, then \((p,wu)\) is a copy of \(Y\), and \(\iota_{wu}(y)=w\,\iota_u(y)\,w^*\).
\item \(\iota_u(\Hom(Y,Y\ot X))\) is the set of all \(v\in F(X)^\circ\) with \(av=va\) for all \(a\in N_u\).
\item For \(\Omega\in F(Y)^\circ\) there are \(b_1,\dots,b_k\in N\) such that \(\sum_jb_j^*b_j=\Omega^*\Omega\) and \(\sum_jb_j^*\iota_u(y)b_j=(\Omega^*\ot1_X)\,y\,\Omega\) for all objects \(X\) and all \(y\in\Hom(Y,Y\ot X)\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) follow at once from \(u^*u=1\) and \(uu^*=1\) and from the fact that all \(y\) commute with \(p\). By \eqref{e:trace} and \eqref{e:factortrace} \(\tau(uyu^*)=\Tr_{F(Y)}(py)=\tau(p)\Tr_{F(Y)}(y)=\tr_Y(y)\).

(c) \(v\) commutes with \(N_u\) if and only if \((u^*\ot1)vu:pF(Y)\to pF(Y\ot X)\) commutes with the left action of \(pNp\). Let \(S\) be such an operator, and let \(a_1,\dots,a_k\in Np\) with \(\sum_ia_ia_i^*=1\). Then \(\tilde S=\sum_ia_iSa_i^*:F(Y)\to F(Y\ot X)\) extends \(S\). For \(b\in N\) we have \(b\tilde S=\sum_{i,j}a_ja_j^*ba_iSa_i^*=\sum_{i,j}a_jSa_j^*ba_ia_i^*=\tilde Sb\). So \(\tilde S\in\Hom(Y,Y\ot X)\).

(d) Let \(a_1,\dots,a_k\) be as before, and let \(b_j=u\,a_j^*\Omega\). Here \(a_j^*\Omega\) maps \(L^2(N)\) into \(pF(Y)\). So \(b_j\in\End_N(L^2(N))=N\). We have \(\sum_jb_j^*b_j=\sum_j\Omega^*a_ja_j^*\Omega=\Omega^*\Omega\) and
\[
b_j^*\iota_u(y)b_j=(\Omega^*a_ju^*\ot1)(u\ot1)yu^*u\,a_j^*\Omega=(\Omega^*\ot1)a_j\,y\,a_j^*\Omega=(\Omega^*\ot1)a_ja_j^*\,y\,\Omega .\qedhere
\]
\end{proof}

\subsection{Haagerup's theorem}

\begin{theorem}[Haagerup {\cite[Theorem~2.3]{Haa89}}]\label{t:haagerup}
For every \(\eps>0\) there is a \(\delta>0\) with the following property. Let \(N\) be a von Neumann algebra, \(K\) a Hilbert space with commuting normal actions of \(N\) from the left and from the right, \(\xi,\eta\in K\) unit vectors and \((b_j)\) a family of elements of \(N\) with \(\sum_jb_j^*b_j=\sum_jb_jb_j^*=1\) and \(\sum_j\|b_j\xi-\eta b_j\|^2<\delta\). Then there is a unitary element \(w\in N\) with \(\|w\xi-\eta w\|<\eps\).
\end{theorem}

\begin{corollary}\label{c:haagerup}
For every \(\eps>0\) there is a \(\delta>0\) such that the conclusion of the theorem also holds, if \(N\) is a factor of type \(\mathrm{II}_1\) and \(b_1,\dots,b_k\in N\) satisfy \(\sum_jb_j^*b_j\le1\), \(\sum_jb_jb_j^*\le1\) and \(\Re\sum_j\langle b_j\xi,\eta b_j\rangle\ge1-\delta\).
\end{corollary}

\begin{proof}
The elements \(a=1-\sum b_j^*b_j\) and \(a'=1-\sum b_jb_j^*\) are positive and have the same trace. We show that there is a family \((c_i)\) in \(N\) with \(\sum c_i^*c_i=a\) and \(\sum c_ic_i^*=a'\). Let \((c_i)\) be a maximal family of elements \(\ne0\) with \(\sum c_i^*c_i\le a\) and \(\sum c_ic_i^*\le a'\). If one of the differences \(a-\sum c_i^*c_i\) and \(a'-\sum c_ic_i^*\) is not \(0\), then both are not \(0\), because they have the same trace. So there are a number \(s>0\) and equivalent projections \(e\ne0\) and \(e'\) in \(N\) such that \(se\) and \(se'\) are at most as large as these differences. If \(z^*z=e\) and \(zz^*=e'\), then \(s^{1/2}z\) can be added to the family, a contradiction.

The sums \(\sum\|b_j\xi\|^2\) and \(\sum\|\eta b_j\|^2\) are at most \(1\), and so \(\sum\|b_j\xi-\eta b_j\|^2\le2\delta\). By the Cauchy--Schwarz inequality both sums are at least \((1-\delta)^2\). Hence
\[
\sum_i\|c_i\xi-\eta c_i\|^2\le2\langle a\xi,\xi\rangle+2\langle\eta a',\eta\rangle\le8\delta .
\]
So the theorem can be applied to the family of all \(b_j\) and \(c_i\).
\end{proof}

\begin{proposition}\label{p:local}
Let \(\cC\) be amenable, let \(F\) be a realization of \(\cC\) on a hyperfinite factor \(N\) of type \(\mathrm{II}_1\), and let \(v\in F(X)^\circ\) and \(\eps>0\). There are an object \(Y\) with \(r(Y)\ge1\), a copy \((p,u)\) of \(Y\) in \(N\) and a morphism \(y\in\Hom(Y,Y\ot X)\) with \(\|y\|\le\|v\|\) and \(\|v-\iota_u(y)\|_2\le\eps\).
\end{proposition}

\begin{proof}
We can suppose that \(\|v\|_2=1\), and use the notation of Section~\ref{sec:object}. Let \((p,u)\) be a copy of the object \(Y\), and let \(\iota=\iota_u\). Let \(g(s)=\min(1,s^{-1/2})\) for \(s\ge0\). We shall use that
\begin{equation}\label{e:g}
s\,g(s)^2=\min(s,1),\qquad s(1-g(s))^2\le(s-1)_+ .
\end{equation}

\emph{Step 1.} Let \(h=g(t_0)\in N\) with \(t_0=\Omega^*\Omega\). Then \(0\le h\le1\). We apply Lemma~\ref{l:copy} (d) to \(\Omega h\) and get \(b_1,\dots,b_k\in N\) with
\[
\sum_jb_j^*b_j=ht_0h=\min(t_0,1)\le1,\qquad\sum_jb_j^*\iota(y)b_j=h\,T(y)\,h
\]
for \(y\in\Hom(Y,Y\ot X)\) and for \(y\in\End(Y)\).

\emph{Step 2.} Let \(\beta_0=\sum_jb_jb_j^*\). For \(y\in\End(Y)\) we have by Lemma~\ref{l:duality}
\[
\tau(\iota(y)\beta_0)=\tau(h\,T(y)\,h)=\tau(h^2T(y))=\tr_Y(y_{h^2}y).
\]
Here \(0\le y_{h^2}\le1\) and \(\tr_Y(1-y_{h^2})=1-\tau(h^2t_0)=\tau((1-t_0)_+)=o(1)\). So \(|\tau(\iota(y)(\beta_0-1))|\le o(1)\|y\|\). By Lemma~\ref{l:copy} (c) \(\iota(\End(Y))\) is the algebra \(N_u'\cap N\). Let \(E\) be the conditional expectation of \(N\) onto it that preserves \(\tau\). Then we have shown that \(\|E(\beta_0)-1\|_1=o(1)\). The closed convex hull of the elements \(z\beta_0z^*\) with unitary \(z\in N_u\) for \(\|\cdot\|_2\) contains exactly one element with the smallest norm. It commutes with \(N_u\), and so it is equal to \(E(\beta_0)\), because \(E(z\beta_0z^*)=E(\beta_0)\). Hence there are unitary elements \(z_1,\dots,z_m\in N_u\) such that
\[
\beta=\frac1m\sum_iz_i\beta_0z_i^*\qquad\text{satisfies}\qquad\|\beta-1\|_1=o(1).
\]
Let \(b_{ij}=m^{-1/2}z_ib_j\) and \(b'_{ij}=g(\beta)b_{ij}\). The \(z_i\) commute with the elements \(\iota(y)\). So
\[
\sum_{i,j}b_{ij}^*b_{ij}\le1,\qquad\sum_{i,j}b_{ij}b_{ij}^*=\beta,\qquad\sum_{i,j}b_{ij}^*\iota(y)b_{ij}=h\,T(y)\,h .
\]
By \eqref{e:g} \(\sum b'_{ij}b'^*_{ij}=\min(\beta,1)\le1\) and \(\sum b'^*_{ij}b'_{ij}\le\sum b_{ij}^*b_{ij}\le1\), and
\begin{equation}\label{e:bdiff}
\sum_{i,j}\|b_{ij}-b'_{ij}\|_2^2=\tau\bigl((1-g(\beta))^2\beta\bigr)\le\tau((\beta-1)_+)=o(1).
\end{equation}

\emph{Step 3.} Let \(\eta=\iota(y_v)\vac\in F(X)\). By Lemma~\ref{l:duality}
\[
\Re\sum_{i,j}\langle b_{ij}\hat v,\eta b_{ij}\rangle=\Re\,\langle\hat v,h\,T(y_v)\,h\vac\rangle=\Re\,\langle(hvh)\,\hat{},T(y_v)\vac\rangle=\Re\tr_Y(y_{hvh}^*y_v).
\]
This number is \(1+o(1)\). For \(\|y_v\|_2=1+o(1)\) and \(v-hvh=(1-h)v+hv(1-h)\), and by Lemma~\ref{l:yw} (d) and (a), Lemma~\ref{l:duality} and \eqref{e:g}
\[
\begin{aligned}
\tr_Y(y_{(1-h)^2})&=\tau((1-h)^2t_0)\le\tau((t_0-1)_+)=o(1),\\
\|y_{(1-h)v}\|_2^2&\le\|v\|^2r(X)\tr_Y(y_{(1-h)^2})=o(1),\\
\|y_{hv(1-h)}\|_2^2&\le\tr_Y(y_{(1-h)v^*h^2v(1-h)})\le\|v\|^2\tr_Y(y_{(1-h)^2})=o(1).
\end{aligned}
\]
If we replace \(b_{ij}\) by \(b'_{ij}\) in the sum, then it changes by \(o(1)\). This follows from the Cauchy--Schwarz inequality and \eqref{e:bdiff}, since \(\sum\|b'_{ij}\hat v\|^2\le1\) and
\[
\|b\hat v\|\le r(X)^{1/2}\|v\|\,\|b\|_2,\qquad\|\eta b\|=\|\iota(y_v)b\|_2\le\|v\|\,\|b\|_2\qquad(b\in N)
\]
by Lemma~\ref{l:leftbounded}, Lemma~\ref{l:copy} (a) and Lemma~\ref{l:yw} (a). Finally \(\|\eta\|=\|y_v\|_2=1+o(1)\). So Corollary~\ref{c:haagerup} for the unit vectors \(\hat v\) and \(\|\eta\|^{-1}\eta\) and the elements \(b'_{ij}\) gives a unitary element \(w\in N\) with \(\|w\hat v-\eta w\|\le\eps\), if all the numbers \(o(1)\) are small enough. Then \(\|v-w^*\iota(y_v)w\|_2\le\eps\). By Lemma~\ref{l:copy} (b) \(w^*\iota(y_v)w=\iota_{w^*u}(y_v)\), and \(\|y_v\|\le\|v\|\).
\end{proof}

\section{The proof of Theorem~\ref{thm:B}}\label{sec:proofB}

If \(p\in N\) is a projection \(\ne0\), then \(H\mapsto Hp\) is an equivalence between the right modules over \(N\) and those over \(pNp\). We have \(\Hom_N(H,K)=\Hom_{pNp}(Hp,Kp)\), the traces of the two algebras differ by the factor \(\tau(p)\), and \(\dim(Hp)_{pNp}=\tau(p)^{-1}\dim H_N\). The functor \(F^p:X\mapsto pF(X)p\) is a realization of \(\cC\) on \(pNp\) with the same dimensions \(r(X)\) as \(F\).

\begin{lemma}\label{l:extend}
Let \((p,u)\) be a copy of an object \(Z\) in \(N\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every object \(Y\) with \(r(Y)\ge1\) there is a copy \((p',u')\) of \(Y\ot Z\) with \(p'\le p\), \(N_{u'}\subseteq N_u\) and \(\iota_{u'}(1_Y\ot y)=\iota_u(y)\) for all objects \(X\) and all \(y\in\Hom(Z,Z\ot X)\).
\item Let \(\cC\) be amenable and \(N\) hyperfinite, \(v\in F(X)^\circ\) and \(\eps>0\). Then there are \(Y\) and \((p',u')\) as in \textup{(a)} and a morphism \(y'\in\Hom(Y\ot Z,Y\ot Z\ot X)\) with \(\|v-\iota_{u'}(y')\|_2\le\eps\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let \(p'\le p\) be a projection with \(\tau(p')=\tau(p)r(Y)^{-1}\). The right modules \(p'F(Y)\) and \(pL^2(N)\) have the same dimension \(\tau(p)\). So there is a unitary operator \(u_1:p'F(Y)\to pL^2(N)\) that commutes with the right action of \(N\). Let
\[
u'=u\,(u_1\ot1_Z):p'F(Y)\otN F(Z)\to pL^2(N)\otN F(Z)=pF(Z)\to L^2(N).
\]
For \(y\in\Hom(Z,Z\ot X)\) we have \((u_1\ot1_Z\ot1_X)(1_Y\ot y)(u_1^*\ot1_Z)=1_{pL^2(N)}\ot y\), and this is the restriction of \(y\) to \(pF(Z)\). So \(\iota_{u'}(1_Y\ot y)=\iota_u(y)\). The algebra \(u_1(p'Np')u_1^*\) is contained in \(\End_N(pL^2(N))=pNp\), and so \(N_{u'}\subseteq u(pNp)u^*=N_u\).

(b) Let \(N_1=pNp\) and \(F_1=F^p\). We regard \(v_1=(u^*\ot1)vu:pF(Z)\to pF(Z\ot X)\) as an element of \(\Hom_{N_1}(F_1(Z),F_1(Z\ot X))\). Let \((s_i)\) be a basis of the right module \(F_1(Z)\) over \(N_1\) and \(v_i=v_1s_i\in F_1(Z\ot X)^\circ\). So \(v_1=\sum_iv_is_i^*\). We apply Proposition~\ref{p:local} to \(F_1\) and to the element \((v_i)_i\oplus(s_i)_i\) of \(F_1(X_1)^\circ\), where \(X_1\) is the direct sum of copies of \(Z\ot X\) and of \(Z\), and to a small number \(\eps'\). We get an object \(Y\), a projection \(p'\le p\) with \(\tau(p')=\tau(p)r(Y)^{-1}\) and a unitary operator \(p'F(Y)p\to pL^2(N)p\) that commutes with the right action of \(N_1\). It extends to an operator \(u_1\) as in the proof of (a). We also get morphisms \(y_i\in\Hom(Y,Y\ot Z\ot X)\) and \(x_i\in\Hom(Y,Y\ot Z)\), whose norms have a bound that does not depend on \(\eps'\), such that \(v_i\) and \(s_i\) are close to \(\iota_{u_1}(y_i)\) and \(\iota_{u_1}(x_i)\) for \(\|\cdot\|_2\). Let \(y'=\sum_iy_ix_i^*\in\Hom(Y\ot Z,Y\ot Z\ot X)\), and let \(u'\) be the operator from (a). Then
\[
(u^*\ot1)\,\iota_{u'}(y')\,u=\sum_i(u_1\ot1_{Z\ot X})\,y_ix_i^*\,(u_1^*\ot1_Z)=\sum_i\iota_{u_1}(y_i)\,\iota_{u_1}(x_i)^* .
\]
This is close to \(\sum_iv_is_i^*=v_1\) for \(\|\cdot\|_2\), because the norms of \(s_i\) and of \(\iota_{u_1}(y_i)\) are bounded. So \(\iota_{u'}(y')\) is close to \(v\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
It is clear that isomorphic realizations have the same dimensions. Let \(F\) and \(G\) have the same dimensions \(r(X)\). We construct objects \(Z_0=\one\), \(Z_k=Y_k\ot Z_{k-1}\), copies \((p_k,u_k)\) of \(Z_k\) in \(N\) for \(F\) and copies \((q_k,w_k)\) of \(Z_k\) in \(P\) for \(G\), beginning with \(p_0=1\), \(q_0=1\), \(u_0=1\), \(w_0=1\), such that
\begin{equation}\label{e:compatible}
\iota_{u_k}(1\ot y)=\iota_{u_{k-1}}(y),\qquad\iota_{w_k}(1\ot y)=\iota_{w_{k-1}}(y)\qquad(y\in\Hom(Z_{k-1},Z_{k-1}\ot X))
\end{equation}
for all objects \(X\) and \(k\ge1\). For odd \(k\) we use Lemma~\ref{l:extend} (b) for \(F\) to find \(Y_k\) and \((p_k,u_k)\), and then part (a) for \(G\) to find \((q_k,w_k)\). For even \(k\) we exchange the roles of \(F\) and \(G\). Since \(\IrrC\) is countable, \(L^2(N)\) and \(L^2(P)\) are separable and bounded vectors are dense, we can reach that for every \(X\in\IrrC\) the sets
\[
F_\infty(X)=\bigcup_k\iota_{u_k}(\Hom(Z_k,Z_k\ot X)),\qquad G_\infty(X)=\bigcup_k\iota_{w_k}(\Hom(Z_k,Z_k\ot X))
\]
are dense in \(F(X)^\circ\) and \(G(X)^\circ\) for \(\|\cdot\|_2\). (By \eqref{e:compatible} these are increasing unions of subspaces.) Then this is true for all objects \(X\), because by Lemma~\ref{l:copy} (a) \(s\,F_\infty(X)\subseteq F_\infty(X')\) for \(s\in\Hom(X,X')\).

By \eqref{e:compatible} and Lemma~\ref{l:copy} (a) there is exactly one unitary operator \(U_X:F(X)\to G(X)\) with \(U_X\iota_{u_k}(y)\vac=\iota_{w_k}(y)\vac\) for all \(k\) and \(y\in\Hom(Z_k,Z_k\ot X)\), because the norms \(\|y\|_2\) depend only on the dimensions \(r\). The set \(F_\infty(\one)\) is a \(*\)-algebra that is \(\sigma\)-weakly dense in \(N\), and \(\iota_{u_k}(y)\mapsto\iota_{w_k}(y)\) is an isomorphism of it onto \(G_\infty(\one)\). It is implemented by \(U_\one\), and so it extends to an isomorphism \(\theta:N\to P\), \(\theta(a)=U_\one aU_\one^*\). By Lemma~\ref{l:copy} (a) the \(U_X\) are natural in \(X\), we have \(U_X(a\xi b)=\theta(a)U_X(\xi)\theta(b)\) for \(a,b\in F_\infty(\one)\) and hence for \(a,b\in N\), and \(U_{X\ot X'}(\hat v\ot\hat v')=U_X\hat v\ot U_{X'}\hat v'\) for \(v\in F_\infty(X)\) and \(v'\in F_\infty(X')\). These vectors span a dense subspace of \(F(X)\otN F(X')\). For \(\hat v\ot\zeta=(v\ot1)\zeta\) depends continuously on \(\zeta\), and by Lemma~\ref{l:leftbounded} also on \(v\) for \(\|\cdot\|_2\), if \(\zeta\) is bounded. So \(U\) is compatible with the tensor products.
\end{proof}

The proof also gives a statement about one realization. For subfactors it corresponds to the generating property in \cite{Pop94} and to condition 4) in \cite[Theorem~7.1]{Pop99}.

\begin{corollary}\label{c:generating}
Let \(\cC\) be amenable with countable \(\IrrC\), and let \(F\) be a realization of \(\cC\) on a hyperfinite factor \(N\) of type \(\mathrm{II}_1\). There are subfactors \(N\supseteq N_1\supseteq N_2\supseteq\cdots\) of finite index such that for every \(X\) the spaces of the vectors in \(F(X)\) that commute with \(N_k\) have finite dimension, and their union is dense in \(F(X)\).
\end{corollary}

\begin{proof}
We take \(N_k=N_{u_k}\) as in the proof above. By Lemma~\ref{l:copy} (c) the vectors that are bounded and commute with \(N_k\) form the space \(\iota_{u_k}(\Hom(Z_k,Z_k\ot X))\) of finite dimension. For \(X=\one\) this means that \(N_k'\cap N\) has finite dimension. A vector \(\zeta\in F(X)\) that commutes with \(N_k\) is bounded: \(a\mapsto\langle\zeta a,\zeta\rangle\) is a normal positive functional on \(N\), given by an element \(t\ge0\) of \(L^1(N)\) that commutes with \(N_k\). So the spectral projections of \(t\) belong to \(N_k'\cap N\), and \(t\) is bounded. The index of \(N_{u_k}\) in \(N\cong\End_N(p_kF(Z_k))\) is \(l(Z_k)r(Z_k)\).
\end{proof}

\section{Subfactors, groups and other examples}\label{sec:examples}

\subsection{Subfactors}

Let \(N\subseteq M\) be factors of type \(\mathrm{II}_1\) with finite index, and let \(\cC=\cC_{N\subseteq M}\) be the category of the bimodules over \(N\) that are isomorphic to finite direct sums of subbimodules of the tensor powers \(L^2(M)^{\otN k}\), \(k\ge1\). It is a rigid \(C^*\)-tensor category with simple unit, and \(\IrrC\) is countable, because the algebras \(\End(L^2(M)^{\otN k})\) have finite dimension. The inclusion functor is a realization of \(\cC\) on \(N\). Since the index is finite, \(\hat x\ot\hat y\mapsto(xy)\,\hat{}\) defines a bounded map \(\mu_M:L^2(M)\otN L^2(M)\to L^2(M)\) of bimodules. Let \(e_M:L^2(N)\to L^2(M)\) be the inclusion. The standard invariant of \(N\subseteq M\) is the category \(\cC_{N\subseteq M}\) with the object \(L^2(M)\), the morphisms \(\mu_M\) and \(e_M\) and the dimensions \(r\). An isomorphism of the standard invariants of \(N\subseteq M\) and \(P\subseteq Q\) is a unitary equivalence \(\Theta:\cC_{N\subseteq M}\to\cC_{P\subseteq Q}\) of tensor categories that preserves the dimensions \(r\), together with a unitary isomorphism \(\Theta(L^2(M))\cong L^2(Q)\) that carries \(\Theta(\mu_M)\) and \(\Theta(e_M)\) into \(\mu_Q\) and \(e_Q\). For the relation to the lattice of the higher relative commutants see \cite{Bis97} and \cite[Section~7.2]{Tom21}, and for subfactors as algebras in a tensor category \cite{Mue03}. If \(N\subseteq M\) and \(P\subseteq Q\) are extremal, then \(r=d\), and the condition on \(r\) is always satisfied. The category \(\cC_{N\subseteq M}\) is amenable if \(\|\Gamma\|^2\) is equal to the minimal index for the principal graph \(\Gamma\). Indeed, let \(X=L^2(M)\). Then \(d(X)\) is the minimal index \cite[Section~3]{LoR97}, and up to the bijection \(U\mapsto\bar U\) of \(\IrrC\) the matrix \(\Gamma_X\) in Lemma~\ref{l:norm} is the product of the matrix of the graph with its transpose.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
\(N\) and \(P\) are hyperfinite, since they are isomorphic to infinite-dimensional subfactors of \(R\) \cite{Con76}. We apply Theorem~\ref{thm:B} to the inclusion functor \(F\) of \(\cC_{N\subseteq M}\) and to \(G=\Theta\), regarded as a realization of \(\cC_{N\subseteq M}\) on \(P\). We get \(\theta:N\to P\) and the operators \(U_X\), and for \(X=L^2(M)\) a unitary operator \(U:L^2(M)\to L^2(Q)\) with \(U(xy)\,\hat{}=\mu_Q(U\hat x\ot U\hat y)\) for \(x,y\in M\) and \(U\hat a=\theta(a)\,\hat{}\) for \(a\in N\). The elements of \(M\) are the elements of \(L^2(M)^\circ\), because \(M\) has a finite basis over \(N\). So there is a linear bijection \(\pi:M\to Q\) with \(U\hat x=\pi(x)\,\hat{}\). It is multiplicative, \(\pi(1)=1\), and it preserves the scalar products. From \(\langle\pi(y),\pi(x)^*\pi(z)\rangle=\langle\pi(xy),\pi(z)\rangle=\langle xy,z\rangle=\langle y,x^*z\rangle=\langle\pi(y),\pi(x^*)\pi(z)\rangle\) for \(z=1\) we get \(\pi(x^*)=\pi(x)^*\). So \(\pi\) is an isomorphism of \(M\) onto \(Q\), and \(\pi=\theta\) on \(N\). By construction it induces \(\Theta\).
\end{proof}

Without amenability the theorem is false: there are uncountably many irreducible subfactors of \(R\) with index \(6\) that are not isomorphic but have the same standard invariant \cite{BNP07}; see also \cite{BrV15} and \cite{BiN26}.

\subsection{Groups}

Let \(G\) be a countable group and \(\omega\in Z^3(G,\TT)\). Let \(\cC\) be the category of the finite-dimensional \(G\)-graded Hilbert spaces with the associator \(\omega\). Then \(\IrrC=G\) and \(d(g)=1\), and \(\cC\) is amenable if and only if \(G\) is amenable. For \(\alpha\in\Aut(N)\) let \(L^2(N)_\alpha\) be the space \(L^2(N)\) with the actions \(a\cdot\xi\cdot b=a\xi\alpha(b)\). A realization of \(\cC\) on \(R\) with \(r(g)=1\) for all \(g\) is, up to isomorphism, the same as a family of automorphisms \(\alpha_g\) of \(R\), \(\alpha_g\) outer for \(g\ne e\), and unitary elements \(c(g,h)\in R\) with \(\alpha_g\alpha_h=\Ad c(g,h)\,\alpha_{gh}\) and
\[
c(g,h)\,c(gh,k)=\omega(g,h,k)\,\alpha_g(c(h,k))\,c(g,hk),
\]
for a suitable sign convention for \(\omega\). An isomorphism between two of them is given by \(\theta\in\Aut(R)\) and unitary elements \(w_g\) with \(\beta_g=\Ad w_g\,\theta\alpha_g\theta^{-1}\) and the corresponding relation between the elements \(c(g,h)\). So Theorem~\ref{thm:B} says for amenable \(G\) that the injective homomorphisms \(G\to\Out(R)\) are classified by the class of \(\omega\) in \(H^3(G,\TT)\), and that all outer cocycle actions of \(G\) on \(R\) are cocycle conjugate. This is Ocneanu's theorem for \(R\) and outer actions.

Let \(\alpha\) be an automorphism of \(R_{0,1}=R\ot B(\ell^2)\) that multiplies the trace \(\sigma\) by \(\lambda\ne1\), and let \(p\in R_{0,1}\) be a projection with \(\sigma(p)=1\) and \(N=pR_{0,1}p\). The spaces \(pL^2(R_{0,1})_{\alpha^k}\,\alpha^k(p)\) are bimodules over \(N\). They define a realization of the category of the \(\ZZ\)-graded Hilbert spaces with \(r(k)=\lambda^{-k}\) and \(l(k)=\lambda^k\). Theorem~\ref{thm:B} shows that two such automorphisms with the same \(\lambda\) are outer conjugate.

\subsection{Groups of automorphisms of subfactors}

Let \(N\subseteq M\) be an extremal subfactor of finite index with an amenable standard invariant and \(M\cong R\). Let \(\tilde N\subseteq\tilde M\) be either \(N\subseteq M\) or \(N\ot B(\ell^2)\subseteq M\ot B(\ell^2)\), let \(p\in\tilde N\) be a projection with \(p\tilde Np=N\) and \(p\tilde Mp=M\), and let \(\sigma\) be the trace of \(\tilde M\) with \(\sigma(p)=1\). Let \(\alpha\) be an action of a countable group \(G\) on \(\tilde M\) with \(\alpha_g(\tilde N)=\tilde N\), and let \(\lambda_g>0\) be the numbers with \(\sigma\circ\alpha_g=\lambda_g\sigma\). The space \(L_g=pL^2(\tilde N)\alpha_g(p)\) with the actions \(a\cdot\xi\cdot b=a\xi\alpha_g(b)\) is a bimodule over \(N\) with \(r(L_g)=\lambda_g^{-1}\) and \(l(L_g)=\lambda_g\). By \(\xi\ot\eta\mapsto\xi\alpha_g(\eta)\) we get unitary operators \(m_{g,h}:L_g\otN L_h\to L_{gh}\). By \(\xi\ot\hat x\mapsto\xi\alpha_g(x)\) and \(\hat x\ot\xi\mapsto x\xi\) the bimodules \(L_g\otN L^2(M)\) and \(L^2(M)\otN L_g\) are both isomorphic to \(pL^2(\tilde M)\alpha_g(p)\). The maps on \(L_g\otN L_h\) and on \(L_g\otN L^2(M)\) are isometric, because \(v^*v=\lambda_g\alpha_g^{-1}(x^*x)\) for the operator \(v\) that belongs to the bounded vector \(x\in p\tilde N\alpha_g(p)\) of \(L_g\); for the one on \(L^2(M)\otN L_g\) this is clear. This gives unitary operators \(c_g:L_g\otN L^2(M)\to L^2(M)\otN L_g\). So the functor \(K\mapsto\alpha_g(K)=L_g\otN K\otN\bar L_g\) carries \(\cC=\cC_{N\subseteq M}\) to itself. This is the action of \(G\) on the standard invariant. The action \(\alpha\) is called \emph{properly outer} if \(L_g\) does not belong to \(\cC\) for \(g\ne e\); see \cite[Section~1.5]{Pop10}. If \(\lambda_g\ne1\), then this holds automatically, because \(r=l\) for the objects of \(\cC\).

Let \(\beta\) be an action of \(G\) on a pair \(\tilde P\subseteq\tilde Q\) of the same kind, with bimodules \(L'_g\) and operators \(m'_{g,h}\) and \(c'_g\). We say that an isomorphism \(\Theta\) of the standard invariants of \(N\subseteq M\) and \(P\subseteq Q\) \emph{carries \(\alpha\) to \(\beta\)}, if it extends to a unitary equivalence between the tensor category generated by \(\cC_{N\subseteq M}\) and the \(L_g\) and the one generated by \(\cC_{P\subseteq Q}\) and the \(L'_g\), with unitary isomorphisms \(\Theta(L_g)\cong L'_g\) that carry \(\Theta(m_{g,h})\) and \(\Theta(c_g)\) into \(m'_{g,h}\) and \(c'_g\). For properly outer actions this only means that \(\Theta\) intertwines the actions of \(G\) on the spaces of the morphisms between the tensor powers of \(L^2(M)\), that is, on the higher relative commutants. For there are no morphisms between \(K\otN L_g\) and \(K'\otN L_h\) with \(K,K'\in\cC\) and \(g\ne h\).

\begin{corollary}\label{c:actions}
Let \(G\) be amenable, let \(\alpha\) and \(\beta\) be properly outer with the same numbers \(\lambda_g\), let \(\tilde N\) and \(\tilde P\) be of the same type, and let \(\Theta\) be an isomorphism of the standard invariants that carries \(\alpha\) to \(\beta\). Then there are an isomorphism \(\pi:\tilde M\to\tilde Q\) with \(\pi(\tilde N)=\tilde P\) that induces \(\Theta\), and unitary elements \(w_g\in\tilde P\) with \(w_{gh}=w_g\beta_g(w_h)\) and \(\pi\alpha_g\pi^{-1}=\Ad w_g\,\beta_g\) for all \(g,h\in G\).
\end{corollary}

For strongly amenable subfactors this is due to Popa, for type \(\mathrm{II}_1\) in \cite[Theorem~3.1]{Pop10} and for \(G=\ZZ\) and \(\lambda_1\ne1\) in \cite[Corollary~2.2]{Pop10}. From the second case he derived the classification of the subfactors of type \(\mathrm{III}_\lambda\), \(0<\lambda<1\), that have a discrete decomposition with a strongly amenable graph.

\begin{proof}
Let \(\mathcal D\) be the category of the finite direct sums of bimodules \(K\otN L_g\) with \(K\in\cC\) and \(g\in G\). Since \(L_g\otN K\cong\alpha_g(K)\otN L_g\), this is a rigid \(C^*\)-tensor category. The bimodules \(U\otN L_g\) with \(U\in\IrrC\) are irreducible and have the dimension \(d(U)\). No two of them are isomorphic. For if \(U\otN L_g\cong V\otN L_h\), then \(L_{gh^{-1}}\cong L_g\otN\bar L_h\) is contained in \(\bar U\otN V\), and so \(g=h\) and \(U\cong V\).

The category \(\mathcal D\) is amenable. Indeed, let \(X=\bigoplus_iK_i\otN L_{g_i}\) be a finite direct sum with \(K_i\in\IrrC\), and let \(\eps>0\). There is a finite set \(S\ne\emptyset\) in \(G\) such that for every \(i\) at most \(\eps|S|\) elements \(h\in S\) satisfy \(g_ih\notin S\). Let \(\Psi\subseteq\IrrC\) satisfy \eqref{e:foelner} with \(\eps\) for the direct sum of the \(\alpha_{g_ih}^{-1}(K_i)\) over all \(i\) and all \(h\in S\), and let \(\Phi\) be the set of all \(\alpha_h(U)\otN L_h\) with \(h\in S\) and \(U\in\Psi\). We have
\[
K_i\otN L_{g_i}\otN\alpha_h(U)\otN L_h\cong\alpha_{g_ih}\bigl(\alpha_{g_ih}^{-1}(K_i)\otN U\bigr)\otN L_{g_ih}.
\]
If \(g_ih\in S\), then the irreducible subobjects of this bimodule that do not belong to \(\Phi\) come from the \(Z\notin\Psi\) that are contained in \(\alpha_{g_ih}^{-1}(K_i)\otN U\). So the left side of \eqref{e:foelner} for \(X\) and \(\Phi\) is at most
\[
\eps\sum_{U\in\Psi}d(U)^2+\sum_i\eps|S|\,d(K_i)\sum_{U\in\Psi}d(U)^2\le\eps\,(1+d(X))\sum_{W\in\Phi}d(W)^2 .
\]

The inclusion functor and \(\Theta\) are realizations of \(\mathcal D\) on \(N\) and \(P\) with the same dimensions \(r(U\otN L_g)=d(U)\lambda_g^{-1}\). Theorem~\ref{thm:B} gives \(\theta:N\to P\) and unitary operators \(U_X\), and as in the proof of Theorem~\ref{thm:A} we get an isomorphism \(\pi:M\to Q\) that extends \(\theta\) and induces \(\Theta\). With matrix units of \(\tilde N\) and \(\tilde P\) we extend \(\pi\) to an isomorphism \(\pi:\tilde M\to\tilde Q\) and \(U_{L_g}\) to a unitary operator \(W_g:L^2(\tilde N)\to L^2(\tilde P)\) with
\[
W_g(a\xi\alpha_g(b))=\pi(a)\,W_g(\xi)\,\beta_g(\pi(b))\qquad(a,b\in\tilde N,\ \xi\in L^2(\tilde N)).
\]
So \(W_g\pi^{-1}\) commutes with the left action of \(\tilde P\), and there is a unitary element \(w_g\in\tilde P\) with \(W_g(\xi)=\pi(\xi)w_g\). Then \(w_g\beta_g(\pi(b))=\pi(\alpha_g(b))w_g\) for \(b\in\tilde N\). The operators \(U_X\) are compatible with the morphisms \(m_{g,h}\) and \(c_g\), and this means that \(w_{gh}=w_g\beta_g(w_h)\) and \(w_g\beta_g(\pi(x))=\pi(\alpha_g(x))w_g\) for \(x\in M\). Since \(\tilde M\) is generated by \(M\) and \(\tilde N\), the last equation holds for all \(x\in\tilde M\).
\end{proof}

The same proof applies to cocycle actions, that is, to automorphisms with \(\alpha_g\alpha_h=\Ad u(g,h)\,\alpha_{gh}\) and unitary elements \(u(g,h)\in\tilde N\) that satisfy the cocycle equation. One takes \(m_{g,h}(\xi\ot\eta)=\xi\alpha_g(\eta)u(g,h)\).

\subsection{Compact groups and quantum groups}

Let \(K\) be a compact group with a countable base, and let \(\alpha\) be a minimal action of \(K\) on \(M\cong R\) for which only \(e\) acts trivially. Let \(N=M^K\). For a finite-dimensional unitary representation \(\pi\) of \(K\) on \(H_\pi\) let \(F(\pi)\) be the completion of the space of the fixed points of \(\pi\ot\alpha\) in \(H_\pi\ot M\) for the scalar product given by the trace. This is a bimodule over \(N\) with dimension \(\dim\pi\) from both sides, and \(F\) is a realization of \(\Rep(K)\); compare \cite[Section~4.6]{HF26}. The category \(\Rep(K)\) is amenable: for a self-conjugate representation \(X\) the operator \(\Gamma_X\) in Lemma~\ref{l:norm} is the multiplication with the character of \(X\) on the space of the square integrable class functions, and so its norm is \(\dim X\). Hence the lemma applies to the subcategory that is generated by \(X\). This is enough, because every representation is contained in a self-conjugate one, and \eqref{e:foelner} for \(X\) concerns only this subcategory. One can recover \(M\) and \(\alpha\) from \(F\) and the spaces \(H_\pi\). So Theorem~\ref{thm:B} shows that two such actions are conjugate. The same argument applies to the minimal actions of the compact quantum groups of Kac type with amenable dual, and gives the theorem of Masuda and Tomatsu \cite{MaT07} for \(R\).

\section{Existence}\label{sec:existence}

Here we prove Theorem~\ref{thm:C}. We use the standard solutions \(R_V:\one\to\bar V\ot V\) of the conjugate equations, \(R_V^*R_V=d(V)\), and the partial traces
\[
(\Tr_V\ot\id)(x)=(R_V^*\ot1)(1_{\bar V}\ot x)(R_V\ot1)\in\Hom(A,B)\qquad(x\in\Hom(V\ot A,V\ot B)).
\]
For \(A=B\) we have \(\Tr_A\circ(\Tr_V\ot\id)=\Tr_{V\ot A}\) for the traces \(\Tr_A\) of \(\cC\) with \(\Tr_A(1)=d(A)\). Now let \(\tr_A=d(A)^{-1}\Tr_A\).

\begin{lemma}\label{l:recouple}
Let \(U\in\IrrC\), \(z\in\Hom(U,U\ot X)\), and let \(Z\) be an object. For \(V\in\IrrC\) let \(B_V\) be an orthonormal basis of \(\Hom(U,V\ot Z)\). Then
\[
\sum_{V\in\IrrC}d(V)\sum_{t\in B_V}(\Tr_V\ot\id)\bigl((t\ot1_X)zt^*\bigr)=d(U)\,1_Z\ot(\Tr_U\ot\id)(z).
\]
\end{lemma}

\begin{proof}
For \(t\in B_V\) let \(t'=(1_{\bar V}\ot\bar R_U^*)(1_{\bar V}\ot t^*\ot1_{\bar U})(R_V\ot1_Z\ot1_{\bar U})\in\Hom(Z\ot\bar U,\bar V)\), where \(\bar R_U:\one\to U\ot\bar U\) is the other solution. By the conjugate equations \((1_{\bar V}\ot t^*)(R_V\ot1_Z)=(t'\ot1_U)(1_Z\ot R_U)\). So
\[
(\Tr_V\ot\id)\bigl((t\ot1)zt^*\bigr)=(1_Z\ot R_U^*\ot1_X)\,(t'^*t'\ot z)\,(1_Z\ot R_U).
\]
By Frobenius reciprocity the elements \((d(V)/d(U))^{1/2}t'^*\) with \(t\in B_V\) form an orthonormal basis of \(\Hom(\bar V,Z\ot\bar U)\). So \(\sum_Vd(V)\sum_{t\in B_V}t'^*t'=d(U)\,1_{Z\ot\bar U}\), and the lemma follows.
\end{proof}

\subsection{The construction}

Let \(\IrrC=\{X_1,X_2,\dots\}\), where objects may occur more than once. We choose objects \(Y_1,Y_2,\dots\) one after the other. Let \(Z_0=\one\) and \(Z_{k-1}=Y_{k-1}\ot\cdots\ot Y_1\), and let \(A_k\) be the direct sum of \(Z_{k-1}\), of the \(Z_{k-1}\ot X_i\) with \(i\le k\), and of the conjugates of all these objects. We apply \eqref{e:foelner} to \(A_k\cong\bar A_k\) and pass to the conjugate objects. So there is a finite set \(\Phi_k\ne\emptyset\) in \(\IrrC\) with
\begin{equation}\label{e:rightfoelner}
\sum_{V\in\Phi_k}\ \sum_{U\in\IrrC\setminus\Phi_k}m(U,V\ot A_k)\,d(U)\,d(V)\le\frac1k\sum_{V\in\Phi_k}d(V)^2 .
\end{equation}
Let \(Y_k=\one\oplus\bigoplus_{V\in\Phi_k}V\ot\CC^{n_V}\) with natural numbers \(n_V\) for which there is a number \(\nu_k\) with \(|n_V-\nu_kd(V)|\le\frac1k\nu_kd(V)\) for \(V\in\Phi_k\), and with \(d(Y_k)\ge k+1\).

For an object \(X\) let \(\mathcal V(X)\) be the union of the spaces \(\Hom(Z_k,Z_k\ot X)\), where \(y\) is identified with \(1_{Y_{k+1}}\ot y\). With the scalar product \(\langle y,y'\rangle=\tr_{Z_k}(y'^*y)\) this is a pre-Hilbert space. Let \(F(X)\) be its completion. The \(*\)-algebra \(\mathcal V(\one)=\bigcup_k\End(Z_k)\) has the trace \(\tr\), and it acts on \(F(X)\) by \(a\cdot y=(a\ot1_X)y\) and \(y\cdot a=ya\). Let \(N\) be the von Neumann algebra generated by \(\mathcal V(\one)\) on \(F(\one)\), with the trace that extends \(\tr\). For \(y\in\Hom(Z_k,Z_k\ot X)\) and \(a\ge0\) in \(\mathcal V(\one)\) we have \(\langle a\cdot y,y\rangle\le d(X)\|y\|^2\tr(a)\) and \(\langle y\cdot a,y\rangle\le\|y\|^2\tr(a)\). So both actions extend to normal actions of \(N\).

\begin{lemma}\label{l:central}
The vectors \(\zeta\in F(X)\) with \(a\zeta=\zeta a\) for all \(a\in N\) are the elements \(1_{Z_k}\ot s\) with \(s\in\Hom(\one,X)\).
\end{lemma}

\begin{proof}
It is clear that these elements have the property. Let \(\zeta\) be a unit vector that commutes with \(N\) and is orthogonal to all of them. We take an element \(y\) of \(\mathcal V(X)\) with \(\|\zeta-y\|_2\le\frac1{10}\). Let \(k\) be so large that \(y\) belongs to \(\Hom(Z,Z\ot X)\) for \(Z=Z_{k-1}\), and let \(W=Y_k\). We write \(\eps_k\) for numbers that depend only on \(k\) and tend to \(0\).

Let \(z\) be the mean of the elements \((a\ot1)(1_W\ot y)a^*\) over the unitary group of \(\End(W\ot Z)\). Since \(\zeta\) is the mean of the \(a\zeta a^*\), we have \(\|\zeta-z\|_2\le\frac1{10}\). The element \(z\) commutes with \(\End(W\ot Z)\), and \(\|z\|\le\|y\|\). So there are \(z_U\in\Hom(U,U\ot X)\) for \(U\in\IrrC\) with \(\|z_U\|\le\|y\|\) such that \(zt=(t\ot1)z_U\) for all \(t\in\Hom(U,W\ot Z)\).

Let \(x\in\Hom(Z,Z\ot X)\). We calculate \(\langle z,1_W\ot x\rangle\). Let \(n'_V\) be the multiplicity of \(V\in\IrrC\) in \(W\), and let \(S_{V,U}=\sum_t(\Tr_V\ot\id)((t\ot1)z_Ut^*)\), where \(t\) runs through an orthonormal basis of \(\Hom(U,V\ot Z)\). Then
\begin{equation}\label{e:zx}
\langle z,1_W\ot x\rangle=\frac1{d(W)d(Z)}\sum_Vn'_V\sum_U\Tr_Z(x^*S_{V,U}),
\end{equation}
and \(\Tr_Z(x^*S_{V,U})=\sum_t\Tr_U\bigl(t^*(1_V\ot x^*)(t\ot1)z_U\bigr)\) has an absolute value of at most \(m(U,V\ot Z)\,d(U)\,\|x\|\,\|y\|\). In \eqref{e:zx} we replace \(n'_V\) by \(\nu_kd(V)\) for \(V\in\Phi_k\) and by \(0\) for the other \(V\). Since \(\sum_Um(U,V\ot Z)d(U)=d(V)d(Z)\) and
\begin{equation}\label{e:dW}
(1-\tfrac1k)\,\nu_k\sum_{V\in\Phi_k}d(V)^2\le d(W)-1,\qquad d(W)\ge k+1,
\end{equation}
the sum changes by at most \(\eps_k\|x\|\,\|y\|\). Then we replace the sum over all \(V\in\Phi_k\) and \(U\in\IrrC\) by the sum over all \(V\in\IrrC\) and \(U\in\Phi_k\). By \eqref{e:rightfoelner}, which we also use for \(\bar Z\) and with \(U\) and \(V\) exchanged, it changes again by at most \(\eps_k\|x\|\,\|y\|\). By Lemma~\ref{l:recouple} we have now
\[
\bigl|\langle z,1_W\ot x\rangle-\langle1_Z\ot s,x\rangle\bigr|\le\eps_k\|x\|\,\|y\|\,,\quad s=\frac{\nu_k}{d(W)}\sum_{U\in\Phi_k}d(U)\,(\Tr_U\ot\id)(z_U)\in\Hom(\one,X).
\]
We have \(\|s\|\le2\|y\|\) for \(k\ge2\) by \eqref{e:dW}, because \(\|(\Tr_U\ot\id)(z_U)\|\le d(U)\|y\|\). For \(x=1_Z\ot s\) we get \(\|s\|^2\le\|z\|_2\|s\|+2\eps_k\|y\|^2\), and so \(\|s\|\le2\) for large \(k\). For \(x=y\) the real part of \(\langle z,1_W\ot y\rangle\) is at least \(\frac7{10}\), since \(z\) and \(1_W\ot y\) have a distance of at most \(\frac1{10}\) from the unit vector \(\zeta\), and \(\zeta\) is orthogonal to \(1_Z\ot s\). So
\[
\tfrac7{10}-\eps_k\|y\|^2\le|\langle1_Z\ot s,y\rangle|=|\langle1_Z\ot s,y-\zeta\rangle|\le\tfrac1{10}\|s\|\le\tfrac2{10} .
\]
For \(k\to\infty\) this is a contradiction.
\end{proof}

\begin{lemma}\label{l:density}
For every object \(X\) the projection \(e_k\in\End(Z_k\ot X)\) onto the sum of all irreducible subobjects that belong to \(\Phi_k\) satisfies \(\tr(1-e_k)\to0\) for \(k\to\infty\), and there are finitely many \(S_i\in\Hom(Z_k,Z_k\ot X)\) with \(\sum_iS_iS_i^*=e_k\).
\end{lemma}

\begin{proof}
We can suppose that \(X\) is one of the objects \(X_1,\dots,X_k\). Since \(Z_k\ot X=Y_k\ot(Z_{k-1}\ot X)\), we have
\[
d(Z_k)\,d(X)\,\tr(1-e_k)\le d(Z_{k-1})\,d(X)+\sum_{V\in\Phi_k}n_V\sum_{U\notin\Phi_k}m(U,V\ot Z_{k-1}\ot X)\,d(U).
\]
With \eqref{e:rightfoelner}, \eqref{e:dW} and \(d(Z_k)=d(Y_k)d(Z_{k-1})\) the first statement follows. All \(Y_j\) contain \(\one\). So \(Z_k\) contains every \(U\in\Phi_k\), and this gives the \(S_i\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
By Lemma~\ref{l:central} for \(X=\one\) the finite von Neumann algebra \(N\) is a factor. It is generated by an increasing sequence of algebras of finite dimension.

\emph{Dimensions.} The elements \(y\in\mathcal V(X)\) define operators \(a\mapsto ya\) in \(\Hom_N(L^2(N),F(X))\). Let \(e_k\) and \(S_i\) be as in Lemma~\ref{l:density}, and let \(E_k=\sum_iS_iS_i^*\in\End_N(F(X))\). For \(j\ge k\) and \(y\in\Hom(Z_j,Z_j\ot X)\) we have \(E_ky=(1\ot e_k)y\) and
\[
\|y-E_ky\|^2=\tr_{Z_j}\bigl(y^*(1\ot(1-e_k))y\bigr)\le\|y\|^2d(X)\tr(1-e_k).
\]
So \(E_k\to1\) strongly. The trace of the projection \(E_k\) in the commutant of the right action of \(N\) is \(\sum_i\tr_{Z_k}(S_i^*S_i)=d(X)\tr(e_k)\). Since this trace is normal, the dimension of \(F(X)\) as a right module over \(N\) is \(d(X)\). The map \(y\mapsto(y^*\ot1_{\bar X})(1_{Z_k}\ot\bar R_X)\) from \(\Hom(Z_k,Z_k\ot X)\) to \(\Hom(Z_k,Z_k\ot\bar X)\) preserves the norms and extends to an isomorphism of the bimodules \(\overline{F(X)}\) and \(F(\bar X)\). So the dimension from the left is \(d(X)\), too.

\emph{Tensor products.} For \(y,w\in\Hom(Z_k,Z_k\ot X)\) and \(y',w'\in\Hom(Z_k,Z_k\ot X')\) we have
\[
\langle(y\ot1_{X'})y',(w\ot1_{X'})w'\rangle=\tr_{Z_k}\bigl(w'^*(w^*y\ot1_{X'})y'\bigr)=\langle(w^*y)\cdot y',w'\rangle .
\]
So \(\hat y\ot\hat y'\mapsto(y\ot1)y'\) extends to an isometry of \(F(X)\otN F(X')\) into \(F(X\ot X')\). Its range contains \((1\ot e_k\ot1)h=\sum_i(S_i\ot1)\bigl((S_i^*\ot1)h\bigr)\) for every \(h\in\Hom(Z_j,Z_j\ot X\ot X')\), \(j\ge k\), and as before these elements converge to \(h\) for \(k\to\infty\). So the isometry is unitary. With the maps \(F(s)y=(1\ot s)y\) for \(s\in\Hom(X,X')\) the functor \(F\) is a unitary tensor functor, and \(F(\one)=L^2(N)\).

\emph{Morphisms.} If \(F(s)=0\), then \((1\ot s)e_k=\sum_i(1\ot s)S_iS_i^*=0\) for all \(k\), and \(\tr_X(s^*s)=\tr((1\ot s^*s)(1-e_k))\to0\). So \(F\) is injective on morphisms. By Lemma~\ref{l:rotation} (a) with \(K=L^2(N)\) the space \(\Hom(F(X),F(X'))\) has the same dimension as \(\Hom(L^2(N),F(\bar X\ot X'))\), and this is the space of the vectors in \(F(\bar X\ot X')\) that commute with \(N\). By Lemma~\ref{l:central} its dimension is that of \(\Hom(\one,\bar X\ot X')\cong\Hom(X,X')\). So \(F\) is bijective on the spaces of morphisms.

It remains to show that \(N\) has infinite dimension. If \(\cC\) has only one irreducible object, then \(Y_k=\one\ot\CC^{m_k}\) with \(m_k\ge k+1\), and \(N\) is the tensor product of the algebras \(M_{m_k}(\CC)\). In the other case let \(X\in\IrrC\), \(X\ne\one\). If \(N\) were a matrix algebra, then the bimodule \(F(X)\ne0\) would be a direct sum of copies of \(L^2(N)\), and it would contain vectors \(\ne0\) that commute with \(N\). This is not so by Lemma~\ref{l:central}. So \(N\cong R\).
\end{proof}

The proof is related to the theorem of Hayashi and Yamagami \cite{HaY00} and of Neshveyev and Yamashita \cite{NeY17} that the Poisson boundary of an amenable category is trivial for a suitable random walk. The object \(Y_k\) defines a step of a random walk on \(\IrrC\), and by \eqref{e:rightfoelner} the steps are chosen such that one of them is enough to forget all the earlier ones. For subfactors Popa described the model by a similar choice of F\o lner sets and multiplicities \cite[Remark~7.2.1]{Pop99}.

\end{document}